\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.89in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A Disproof of Riemann's General Asymptotic Formula for Fourier Integrals},pdfauthor={C. M. Hong},pdfstartview=FitH}
\newtheorem{theorem}{Theorem}

\newcommand{\dd}{\mathrm d}

\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title[Riemann's Fourier integral formula]{A Disproof of Riemann's General\\ Asymptotic Formula for Fourier Integrals}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{27 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25699549}{10.5281/zenodo.25699549}}
\IfFileExists{A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip} >>} file {A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip) /UF (A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(A_Disproof_of_Riemanns_Fourier_Integral_Formula_Lean.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{The Lean archive is embedded in this PDF.}%
}{\newcommand{\leanarchive}{The Lean archive accompanies this paper as a separate ZIP file.}}
\begin{document}
\begin{abstract}
We give two counterexamples to \S13 of Riemann's memoir on trigonometric series. For one fixed amplitude and phase, the ratio of the Fourier integral to the proposed stationary-phase term tends to $1/2$ along a sequence of integers $n$ and to $+\infty$ at $n+3$. Both predicted magnitudes tend to infinity and both sine factors stay away from zero. A second phase defeats every vanishing amplitude in Riemann's existence assertion. Both phases are completely monotone. We verify all three theorems in Lean, including the Fresnel integral estimate.
\end{abstract}
\maketitle
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 1pt minus 1pt}
\section{Riemann's proposed leading term}
Three steps in frequency can change the curvature at the stationary point
by an arbitrarily large factor while the ratio of the two integrals tends to one. We first detect the failure by finite differences and
then compute its size. Riemann's original power example is unaffected.
In his 1854 memoir, published in 1867, Riemann generalizes an example
with primitive $x^\nu\cos(1/x)$ \cite[\S13, pp.~42--45]{R}. Write
\[
 G=\varphi\cos\psi,\qquad
 I_n=\lim_{\delta\downarrow0}\int_\delta^{2\pi}G'(x)\cos(nx)\,\dd x ,
\]
taking his shift $a=0$. He supposes that $\varphi\to0$, $\psi\to+\infty$
as $x\downarrow0$ and that away from zero the functions and their derivatives
are continuous and have only finitely many extrema. With
$-\psi'(\alpha_n)=n$ his proposed term is
\begin{equation}\label{model}
 M_n=\frac{\sqrt\pi\,n\varphi(\alpha_n)}{\sqrt{2\psi''(\alpha_n)}}\sin\theta_n,
 \qquad \theta_n=\psi(\alpha_n)+n\alpha_n+\pi/4 .
\end{equation}
On p.~44 he says the ratio $I_n/M_n$ will tend to one
\emph{wenn diese Gr\"osse nicht unendlich klein wird} (when this quantity does
not become infinitesimal). We test the formula along integer frequencies
where $|M_n|$ grows without bound. Riemann introduces power-law assumptions only after this assertion.

\begin{theorem}\label{main}
For $\varphi(x)=1-e^{-x}$ there is a fixed phase $\psi$ satisfying the
above conditions, with $\psi'<0<\psi''$, for which the following holds.
For each $T\ge1$ there is an integer $n\ge T$ with a unique stationary
point $\alpha_n\in(0,2\pi)$ such that
\[
 |\sin\theta_n|\ge\tfrac14,\qquad |M_n|\ge T,\qquad
 T|I_n|<|M_n|\quad\text{or}\quad T|M_n|<|I_n|.
\]
The improper integrals exist for every $n$. Both functions and each of
their derivatives are strictly monotone on $(0,\infty)$.
\end{theorem}

Section~4 determines the direction of the error. Only the right half of a
quadratic oscillation contributes at leading order. At $n$ the formula counts both halves. At $n+3$ it uses the curvature of a much narrower region.
\newpage
\section{A family of phases}
Riemann writes \emph{immer so annehmen lassen} (can always be so chosen).
More precisely, he says that if $|x\psi'(x)|\to\infty$, one can always
choose $\varphi(x)\to0$ so that
$|\varphi(x)\psi'(x)|/\sqrt{2\psi''(x)}\to\infty$
\cite[pp.~44--45]{R}. We take magnitudes to avoid a sign convention.

\begin{theorem}\label{second}
There is a positive smooth phase $\psi\to+\infty$ with
$|x\psi'(x)|\to\infty$ as $x\downarrow0$ and
$(-1)^k\psi^{(k)}(x)>0$ for every $k\ge0$ and $x>0$, for which
\[
 \frac{|\psi'(r_j)|}{\sqrt{2\psi''(r_j)}}\le 5r_j
 \quad\text{on a sequence }r_j\downarrow0 .
\]
Consequently no vanishing amplitude gives the asserted limit.
\end{theorem}

\subhead{Construction}
For $s=7$ or $12$ put
\begin{equation}\label{phase}
 \psi(x)=x^{-4}+d+\sum_{j\ge0}q_j^{-s}
   \exp\big(q_j^s(q_j^{-1}-x)\big),\qquad d\in\{0,\pi/2\}.
\end{equation}
Choose the real numbers $q_j\ge10^6+j$ successively, with
$q_{j+1}\ge4q_j$. At step $j$ require also
\begin{equation}\label{sep}
 \left(3+\sum_{i<j}q_i^{2s}e^{q_i^s}\right)^2\le q_j,\qquad
 q_j^{s(j+2)}e^{-q_j}\le 2^{-j}.
\end{equation}
Both conditions hold for sufficiently large $q_j$. For $x\ge2/q_i$ and $k\le i+2$
the absolute $k$th derivative of summand $i$ is at most $2^{-i}$.
This gives local uniform convergence at every derivative order and
justifies termwise differentiation. Every term has derivatives of
alternating sign. The base term makes the signs strict.

Fix $j$ and abbreviate $q=q_j$, $r=1/q$, $E(x)=\exp(q^s(r-x))$,
$F=-\psi'$ and $C=\psi''$. For $x\ge r/2$ we have
\begin{equation}\label{strip}
 F(x)=4x^{-5}+E(x)+B_1(x),\qquad
 C(x)=20x^{-6}+q^sE(x)+B_2(x),
\end{equation}
where $0\le B_1,B_2\le\sqrt q$ and $B_1'=-B_2$. Indeed the sum in
\eqref{sep} majorizes both earlier contributions even at zero, and for
$i>j$ we have $x\ge2/q_i$, so the later ones total at most $2$.

\begin{proof}[Proof of Theorem~\ref{second}]
Take $s=12$ and $d=0$. We have $xF(x)\ge4x^{-4}$. At $r$,
\[
 F(r)\le4q^5+1+\sqrt q\le5q^5,\qquad C(r)\ge q^{12}.
\]
Division gives the claim. Even multiplication by a bounded function
leaves a quantity tending to zero along these points.
\end{proof}

\subhead{The faulty inference}
The distinction is between the size of $H=1/F$ and that of its derivative.
The hypothesis gives $H(x)/x\to0$, whereas the factor to be multiplied
by $|\varphi|$ is $1/\sqrt{2H'(x)}$. Here $H'(r)=C(r)/F(r)^2\ge q^2/25$.
The derivative can have large peaks even when every derivative of $\psi$ is monotone. The theorem concerns divergence to infinity. We prove the weaker subsequence assertion in \S5.
\newpage
\section{Five frequencies}
\begin{proof}[Proof of Theorem~\ref{main}]
Use \eqref{phase} with $s=7$. Since $0\le\varphi(x)\le x$, we may set
$G(0)=0$. Integration by parts gives
\[
 I_m=G(2\pi)+m\int_0^{2\pi}G(x)\sin(mx)\,\dd x
\]
for every integer $m$, proving existence. All derivatives of $\varphi$ of
positive order are $\pm e^{-x}$.

\subhead{The predicted values}
Set $n=\lfloor F(r)-2\rfloor$ and $m=n+4k$ for $0\le k\le4$.
Then $F(r)-3\le m\le F(r)+16$. Equation \eqref{strip} gives
$q^5\le m\le6q^5$ and $F(2r)<m<F(r/2)$. Strict decrease of $F$
puts the unique solution $\alpha_m$ in $[r/2,2r]$.

At the first frequency $x=\alpha_n>r$. On $[r,x]$ the derivative of
$F-E$ has magnitude at most $21q^6$. Thus
\[
 2\le F(r)-F(x)\le 1+21q^6(x-r).
\]
It follows that $E(x)\le e^{-q/21}\le21/q$ and $C(x)\le100q^6$.
At the other four frequencies $y=\alpha_m<r$. Since $F-E$ decreases,
$1\le E(y)\le1+F(y)-F(r)\le17$. Hence
\begin{equation}\label{jump}
 C(\alpha_n)\le100q^6,\qquad q^7\le C(\alpha_{n+4k})\le2000q^7
 \quad(1\le k\le4).
\end{equation}

The minimum of $\psi(t)+mt$ occurs at $\alpha_m$. Comparing the minima
for $m$ and $n$ at each other's minimizing points gives
\[
 0\le(m-n)\alpha_m\le\theta_m-\theta_n
 \le(m-n)\alpha_n\le32/q .
\]
One of $d=0,\pi/2$ makes $|\sin\theta_n|\ge1/2$. Fix a choice that
works for infinitely many $j$ and retain just those indices. Then
$|\sin\theta_m|\ge1/4$ at all five frequencies. For $0<t\le1$,
$t/2\le\varphi(t)\le t$, so
$q^4/4\le\sqrt\pi\,m\varphi(\alpha_m)\le24q^4$.
Combining this with \eqref{jump} gives
\begin{equation}\label{jumpM}
 |M_n|\ge q/200,\qquad
 \sqrt q/2000\le |M_{n+4k}|\le24\sqrt q\quad(1\le k\le4).
\end{equation}

\subhead{The actual values}
The fourth difference with step four,
\[
 D_n=I_n-4I_{n+4}+6I_{n+8}-4I_{n+12}+I_{n+16},
\]
integrates $G'$ against $K(x)=16\sin^4(2x)\cos((n+8)x)$, by the cosine
addition formula. The fourth-order zero at the origin is crucial. We have
\[
 |K(x)|\le256x^4,\qquad |K'(x)|\le1024x^3+256(n+8)x^4.
\]
On $(0,r]$, $|G(x)K'(x)|\le1024x^4+256(n+8)x^5\le4000$.
Integration by parts on $[\delta,r]$ therefore bounds this portion
by $10^4$, uniformly in $\delta$. On $[r,2\pi]$, use $E\le1$ in
\eqref{strip} and $|G'|\le1+xF$ to obtain
\[
 |G'K|\le256\left(x^4+4+x^5(1+\sqrt q)\right)\le10^8\sqrt q.
\]
Taking the limit at zero gives $|D_n|\le10^9\sqrt q$.

\subhead{Contradiction}
Fix $T\ge1$. If all five magnitudes were within a factor $T$
of their predictions, \eqref{jumpM} and the triangle inequality would give
\[
 \frac{q}{200T}\le |I_n|
 \le |D_n|+15\max_{1\le k\le4}|I_{n+4k}|
 \le(10^9+360T)\sqrt q .
\]
For the retained $j$ with $\sqrt q>10^{12}T^2$ this is impossible,
and all five frequencies and predicted magnitudes exceed $T$.
\end{proof}

\newpage
\section{Which way does the formula fail?}
\begin{theorem}\label{sharp}
For the fixed phase and retained indices of \S3,
\[
 \frac{I_n}{M_n}\longrightarrow\frac12,\qquad
 \frac{I_{n+h}}{M_{n+h}}\longrightarrow+\infty\quad(h=3,4,\ldots,16).
\]
Each of the latter ratios has order $\sqrt q$. Throughout, $|M_m|\to\infty$ and $|\sin\theta_m|\ge1/4$.
\end{theorem}
\begin{proof}
Take $m=n$ or $m=n+h$, $3\le h\le16$. Since $F(r)-3<n\le F(r)-2$,
all fourteen shifted frequencies lie between $F(r)$ and $F(r)+16$.
The bounds \eqref{jump} and \eqref{jumpM} and the sine estimate apply
unchanged. They use only these inequalities and $0\le m-n\le16$.
The estimates below are uniform over this finite set.
On $[r/2,2r]$ we have $C\ge q^6/4$, so $|F(r)-m|\le16$ implies
$|\alpha_m-r|\le64q^{-6}$. Put $P(x)=mx+\psi(x)$. Between $r$ and
$\alpha_m$, $|P'|\le16$ by monotonicity. Thus
\[
 m=4q^5+O(\sqrt q),\qquad q\varphi(\alpha_m)\to1,\qquad
 P(r)+\pi/4=\theta_m+O(q^{-6}).
\]
Write $J_\pm=\int_0^{2\pi}\varphi(x)e^{i(\psi(x)\pm mx)}\,\dd x$.
Then $I_m=G(2\pi)+(m/2)\operatorname{Im}(J_+-J_-)$.

\subhead{Away from the stationary point}
On an interval where a phase derivative is monotone and has modulus at
least $L>0$, the integral with amplitude $\varphi$ has modulus at most $6\sup\varphi/L$.
Indeed, integrate by parts against the exponential, using that the
variation of the reciprocal derivative is at most $1/L$ and that
$\varphi$ is positive and increasing. We may first truncate at zero.
This gives $J_-=O(m^{-1})$ since $m+F\ge m$.

For $0<x\le r-q^{-5}$ we have $F(x)\ge E(x)\ge e^{q^2}\ge7q^5$,
whereas $m\le6q^5$. The derivative bound gives $6/q^5$ for this
piece of $J_+$. The remaining interval up to $r$ contributes at most
$q^{-5}$ by length alone.
On the right, fix $T\ge1$. At $r+Tq^{-3}<2r$ we have
$P'\ge Tq^3/4-16$ for large $q$. Since $\varphi\le2/q$ up to $2r$,
the tail from $r+Tq^{-3}$ to $2r$ is $O(q^{-4}/T)$.
Beyond $2r$ the bound is $O(q^{-5})$ since $P'(2r)\gg q^5$.

\subhead{The surviving half}
For $x=r+q^{-3}y$, $0\le y\le T$, uniformly,
\[
 q\varphi(x)=1+o(1),\qquad P(x)-P(r)=10y^2+o(1).
\]
Indeed $x^{-4}=q^4-4q^2y+10y^2+O_T(q^{-2})$.
The linear term cancels against $m(x-r)$ up to $O_T(q^{-2})$.
The sum of exponentials in \eqref{phase} changes by at most
$(1+\sqrt q)Tq^{-3}$ by \eqref{strip}. Since $q\varphi(x)\le2$ on this
interval for large $q$, dominated convergence applies. Letting $q\to\infty$
and then $T\to\infty$ gives
\[
 q^4e^{-iP(\alpha_m)}J_+\ \longrightarrow\
 \int_0^\infty e^{10iy^2}\,\dd y=\frac{\sqrt\pi}{2\sqrt{10}}e^{i\pi/4}.
\]
For $\epsilon>0$ the damped Gaussian integral equals
$\tfrac12\sqrt{\pi/(\epsilon-10i)}$ with the principal square root.
On $[T,\infty)$ the weight $e^{-\epsilon y^2}$ decreases, so the
same integration by parts bounds the tail by $6/(20T)$ uniformly in
$\epsilon\ge0$. We may therefore let $\epsilon\downarrow0$.
Since $|\sin\theta_m|\ge1/4$, it follows that
\begin{equation}\label{profile}
 I_m\sim\sqrt{\pi/10}\,q\sin\theta_m
 \sim\frac{\sqrt\pi\,m\varphi(\alpha_m)\sin\theta_m}{2\sqrt{40}\,q^3},
 \qquad
 \frac{I_m}{M_m}\sim\frac12\sqrt{\frac{C(\alpha_m)}{20q^6}}.
\end{equation}
At $n$, the bound $E(\alpha_n)\le e^{-q/21}$ gives $C(\alpha_n)\sim20q^6$.
At every shifted frequency apply \eqref{jump}. The sine cancels
with its sign intact. Since $\theta_{n+h}-\theta_n=O(q^{-1})$,
\eqref{profile} also gives $I_{n+h}/I_n\to1$.
\end{proof}

\subhead{Why the quadratic approximation fails}
The exponential changes by a factor of $e$ over a distance $q^{-7}$,
far shorter than $C(\alpha_m)^{-1/2}$. At $n$ the stationary point
lies to the right of $r$, but only by $O(q^{-6})$. On the $q^{-3}$
scale the left half of the quadratic approximation is lost. At $n+h$
the curvature at the minimum is much larger, yet the same right half
still supplies the leading term. For estimates with uniform derivative
bounds see \cite{ABZ,KPY}.

\newpage
\section{What survives}
\subhead{A weaker existence assertion}
Suppose $F>0$, $C=-F'>0$ and $xF(x)\to\infty$. Set $H=1/F$ and
$H(0)=0$. Since $H(x)/x\to0$, the mean value theorem on $[0,b]$
for successively smaller $b$ gives points $t_j\to0^+$ with
$2H'(t_j)\le 2^{-4j}$. A single admissible amplitude works at all of them.
Indeed, take
\[
 \varphi(x)=\sum_{j\ge0}2^{-j}(1-e^{-x/t_j}),
 \qquad
 \frac{\varphi(t_j)F(t_j)}{\sqrt{2C(t_j)}}=
 \frac{\varphi(t_j)}{\sqrt{2H'(t_j)}}\ge 2^j(1-e^{-1}).
\]
The series converges uniformly for $x\ge0$, so $\varphi(0)=0$ and
$\varphi$ is continuous there. On $x\ge a>0$, $\lambda^k e^{-a\lambda}$
is bounded for $\lambda>0$ at every fixed order $k$. Termwise
differentiation gives strict monotonicity at every order. Thus even
for the phase of Theorem~\ref{second}, one can have divergence along
a sequence, although divergence as $x\downarrow0$ is impossible.

\subhead{The interpretation}
We compare frequencies at which the predicted magnitude is large.
Our argument does not address a reading that requires a positive lower
bound for $|M_n|$ at \emph{every} sufficiently large integer. Such a
requirement would also exclude Riemann's motivating example.
For $\varphi=x^\nu$, $\psi=1/x$ and $0<\nu<1/2$, \eqref{model} gives
\[
 M_n=\frac{\sqrt\pi}{2}n^{(1-2\nu)/4}\sin(2\sqrt n+\pi/4).
\]
Put $y_k=(k\pi-\pi/4)/2$, $n=\lfloor y_k^2\rfloor$. Then
$0\le y_k-\sqrt n<1/(y_k+\sqrt n)$, so the sine is $O(n^{-1/2})$
and $M_n\to0$ on these integers. This is compatible with growth
on other sequences.
\subhead{Earlier discussions}
The 1876 edition retains both assertions \cite[p.~248]{W}.
Genocchi \cite[offprint, pp.~3--34]{Ge} notes possible errors in two other passages
on pp.~6 and 22, concerning a factorial sine series and a logarithmic
series. Neither his discussion nor the summaries in
\cite[p.~94]{S} and \cite[pp.~157--158]{G} give these counterexamples.

\subhead{The moving stationary point}
Martin \cite[\S5, p.~6, (24)--(25)]{M} already questions the usefulness
of the estimate because the stationary point moves. He then gives
$R(m)=O(m^{-1})$ by integration by parts, leaving the integration
range unspecified. This bound does not extend to our singular endpoint.
Taking $R(m)=\operatorname{Im}J_+$, the limit in \S4 gives
$m|R(m)|\to\infty$ along all the indicated sequences. The usual argument
would need control of $(\varphi e^{i\psi})'$ near zero.

\smallskip\noindent{\footnotesize\textbf{Formal verification.}
Lean 4 verifies Theorems~1--3, including \eqref{profile}, the signed
limits, their stated growth bounds and the conclusion for $R(m)$.
It also verifies the weaker existence result and the power-example
limit. \leanarchive\par}
\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work, Lean formalization and drafting text. The author directed the research.\par}

\end{document}